\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\title{Prime divisors shared by neighbours in reflected product identities}
\author{Hugejile Liang}\date{}
\begin{document}\maketitle
\begin{abstract}
We compute the prime powers shared by the input and output neighbours in a reflected product identity. For proportional inputs, slope constants determine the possible shared primes in the nondegenerate case. We separate common polynomial factors in the degenerate case. For polynomial completions of degree at least three, sampled uniformly over all admissible parameters of bounded absolute value, we obtain a limiting law for the retained part normalized by a residual polynomial. With nonzero slope constants the limiting covariance of the two logarithmic losses is the negative of a sum of squares. In a cubic example the probability of no loss on either side is 75/119 and the mean fraction retained on each side is 119/144.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11A05, 11N32.\par
\par
\noindent\textit{Short title.} Divisors of reflected products.\par}
\section{Signed centres and prime powers}
Write the two marked neighbours of an even integer $x$ as $x-1$ and $x+1$. The signs matter because replacing a centre by its negative exchanges the two labels up to a sign. Let $n\ge2$ be even, take nonzero even integers $x_1,\ldots,x_n,z$, and put
\[
 A=\prod_i(x_i+1),\qquad B=\prod_i(x_i-1),\qquad D=(A-B)/2.
\]
We study completions satisfying
\begin{equation}\label{identity}
 (z+1)A-(z-1)B=2.
\end{equation}
For two inputs, expansion gives $z(x_1+x_2)=-x_1x_2$. Taking $x_1=-a,x_2=b,z=c$ gives $1/a=1/b+1/c$. Our question for any even number of inputs is how much of $z^2-1$ can be accounted for by their neighbours. For polynomials, boundedness and periodicity of common divisors are classical consequences of coprimality over the rationals, as discussed by Bodin and D\`ebes~\cite{BD}. See also the polynomial gcd problems studied in \cite{FD,FP}. Here we first work pointwise, without assuming any polynomial parametrisation. All gcds are nonnegative.
\begin{theorem}\label{point}
If $D\ne0$, the only possible completion is $z=1+(1-A)/D$. It works precisely when it is a nonzero even integer. For any completion,
\begin{align*}
 \gcd(z+1,B)&=\gcd(z-1,A)=1,\\
 G:=\gcd(z^2-1,AB)&=\gcd(A,B-1)\gcd(B,A-1).
\end{align*}
In particular, for an odd prime $p\mid A$ the exponent of $p$ in $G$ is $\min(\sum_i v_p(x_i+1),v_p(B-1))$, with $v_p(0)=+\infty$.
\end{theorem}
\begin{proof}
The two odd products in (\ref{identity}) are coprime. This gives both cross coprimalities and $\gcd(A,B)=1$, so $D$ is coprime to $AB$. Rearrangement gives $D(z-1)=1-A$ and $D(z+1)=1-B$. Take gcds with $B$ and $A$ respectively. If $D=0$, the identity forces $A=B=1$, which is impossible since $|AB|\ge3^n$.
\end{proof}
\section{Constants depending only on the slopes}
Let $x_i=a_it$ for fixed nonzero integers $a_i$, and consider nonzero integer $t$ giving even inputs and a completion. Define
\[
 K_i=2\prod_{j\ne i}(a_i+a_j)-a_i^{n-1}.
\]
For $K_i\ne0$ let $M_i$ be the largest positive divisor of $|K_i|$ coprime to $a_i$.
The finite product principle also occurs in \cite[Proposition 2.3]{BD}. Here the local classes can be read from the slopes before computing the output polynomial.
\begin{theorem}\label{slopes}
For each admissible parameter in the preceding sense,
\[
 \gcd(z^2-1,x_i^2-1)=\gcd(K_i,x_i^2-1).
\]
If every $K_i$ is nonzero, put $M=\prod_i M_i$. Then $G\mid M$, and $G$ is determined by $t\bmod M$. If an entire progression $t=b+hu$, $h>0$, gives completions apart from finitely many exceptions, the density in positive $u$ of $G=1$ equals
\[
 \prod_{p\mid M}\left(1-\frac{\#\{u\bmod p:\ b+hu\equiv\pm a_i^{-1}\pmod p\text{ for some }i\text{ with }p\mid M_i\}}{p}\right).
\]
\end{theorem}
\begin{proof}
Modulo $x_i-1$ one has $t\equiv a_i^{-1}$ and $a_i^{n-1}(A-1)\equiv K_i$. Modulo $x_i+1$ one has $t\equiv-a_i^{-1}$ and $a_i^{n-1}(B-1)\equiv K_i$, since $n$ is even. A modulus of absolute value one contributes trivially. Apply the proof of Theorem~\ref{point} and coprimality of $x_i-1$ and $x_i+1$. No prime of $a_i$ divides $x_i^2-1$. The inequality $\min(v,\sum_i w_i)\le\sum_i\min(v,w_i)$ gives $G\mid M$ prime by prime. Thus the product in Theorem~\ref{point} may be computed by including $M$ as an extra argument in each gcd. For divisibility by a prime one may take the union of the individual events. Counting residues by the Chinese remainder theorem proves the formula, even when $p\mid h$.
\end{proof}
If $K_i=0$ the entire absolute value $|x_i^2-1|$ divides $z^2-1$. For example $(a_1,a_2)=(2,-1)$ gives $K_1=0$ and $z=2t$ for even nonzero $t$. This linear example illustrates the identity only. It does not establish the existence of a degenerate completion of degree at least three.
\section{New prime factors on each side}
\begin{theorem}
Suppose $D$ is not identically zero as a polynomial in $t$, and infinitely many parameters give completions. Outside the zeros of $D$ the output equals an odd polynomial $P\in\mathbb Q[t]$. Assume also $\deg P\ge3$ and all $K_i\ne0$. For each sign the largest positive divisor of $|z\pm1|$ coprime to $AB$ is at least $c|z\pm1|^\kappa$ for some $c,\kappa>0$ depending only on the slopes, for all sufficiently large $|t|$ giving completions.
\end{theorem}
\begin{proof}
Divide $(2-A-B)/2$ by $D$ over $\mathbb Q[t]$, writing the quotient as $P$ and remainder as $R$. Let $q$ be the least positive integer clearing the coefficients of $P$. On integral completions $qR(t)/D(t)$ is integral and tends to zero as $|t|$ grows. Thus $R$ has infinitely many zeros and vanishes identically. Since $A(-t)=B(t)$, the quotient is odd. Integrality of $P(t)$ and evenness of all entries are determined modulo $2q$, with zero values excluded separately.

Let $S=\{p\text{ prime}:p\mid2qM\}$. For either sign $F=q(P\pm1)$ has at least two distinct complex roots. Otherwise it is a scalar times $(t-\alpha)^d$ and its missing term of degree $d-1$ forces $\alpha=0$, contradicting $F(0)=\pm q$. The Gross--Vincent bound in \cite[Theorem A]{BEG} gives $[F(t)]_S\ll |F(t)|^{1-\kappa}$ for the largest divisor supported on $S$. Removing it leaves a divisor of $|z\pm1|$ of the required size, coprime to $AB$ by Theorem~\ref{slopes}.
\end{proof}
The prime divisors obtained here are new relative to the input neighbours at the same parameter. They may occur at earlier parameters. The lower bound concerns their product with multiplicity and gives no comparable bound for a single prime. The argument allows both output neighbours to be composite.
\begin{corollary}
Write $d=\deg P$ under the preceding hypotheses. On each side the part coprime to $AB$ is $\gg_\epsilon |z\pm1|^{1-2/d-\epsilon}$ for each $\epsilon>0$. If $P\pm1$ has no repeated root, the exponent on that side can be replaced by $1-1/d-\epsilon$. The constants here need not be effective.
\end{corollary}
\begin{proof}
All zeros of $A$ are real, so Rolle's theorem, counting repeated roots, gives only real zeros of $A'$. At a multiple root of $A-1$,
\[
 A''/A=-\sum_i a_i^2/(1+a_it)^2<0.
\]
Thus no root of $A-1$ has multiplicity above two. The same holds for $B-1$. Since $D(P-1)=1-A$ and $D(P+1)=1-B$, the maximum root multiplicity $m$ of $F$ is at most two. Let $R_0$ be the product of its distinct primitive irreducible factors. Then $r=\deg R_0\ge2$ and $F$ divides $C R_0^m$ in $\mathbb Z[t]$ for a fixed nonzero integer $C$. By \cite[Theorem 2.1(i)]{BEG}, for every $\delta>0$,
\[
 [F(t)]_S\le |C|[R_0(t)]_S^m\ll_\delta |R_0(t)|^{m/r+m\delta}\ll_\delta |t|^{m+rm\delta}.
\]
Choose $rm\delta<d\epsilon$ and use $|F(t)|\asymp |t|^d$.
\end{proof}
\section{When a slope constant vanishes}
Retain the polynomial completion and $d\ge3$, now allowing $K_i=0$. We give a criterion for the part of each neighbour coprime to the input neighbours to grow outside a set of density zero. Write $F=q(P\pm1)$ for the chosen sign, and $U=AB$. Factor over the integers as $F=cHR$, where $c$ is the content up to sign, $H$ collects with full multiplicity all primitive irreducible factors dividing $U$, and $R$ is the remaining primitive factor. Let $V(t)$ be the largest positive divisor of $|P(t)\pm1|$ coprime to $U(t)$ at a completion.
\begin{theorem}
If $R$ is constant then $V(t)\le |c|$. Otherwise, for each fixed $B_0\ge1$, the number of completions with $1\le |t|\le X$ and $V(t)\le B_0$ is $O_{F,U,B_0}((1+\log X)^s)$, where $s$ is the number of distinct prime divisors of $2q\operatorname{Res}(R,U)$. If $R$ has at least two distinct complex roots then $V(t)\gg |R(t)|^\kappa$ for some $\kappa>0$ at all sufficiently large completions.
\end{theorem}
\begin{proof}
Every prime divisor of $H(t)$ divides $U(t)$, by Gauss's lemma applied to each factor separately. This proves the first case. Otherwise the resultant is a nonzero integer in the ideal generated by $R,U$ in $\mathbb Z[t]$, by the Sylvester matrix identity. Let $S$ consist of the $s$ indicated primes. The part of $|R(t)|$ outside $S$ divides $V(t)$, since none of its primes divides $q$ or $U(t)$. If $V(t)\le B_0$, then $|R(t)|=b\prod_{p\in S}p^{e_p}$ with $1\le b\le B_0$ integral. Each exponent has $O_{F,U}(1+\log X)$ choices by polynomial growth. Each signed value occurs at most $\deg R$ times. This proves the count, and the last assertion follows from \cite[Theorem A]{BEG} applied to $R$. The proof also covers a single distinct root in the counting assertion. Since completion parameters form residue classes up to finite exceptions, the exceptional proportion tends to zero among all completion parameters if there are infinitely many.
\end{proof}
\section{The size lost to old primes}
The distribution of polynomial valuations on prime-power residue classes is a classical ingredient in the study of $S$-parts. See in particular Moreschi~\cite[Propositions 2.2 and 4.3]{Mor}. Here the set of removed primes depends on the parameter through the input neighbours. We include an elementary argument for the ratio and compute its joint version for the cubic below.

Keep the notation $F=cHR$, $U=AB$ of the preceding section, for one fixed sign. Define $S$ now to be the primes dividing $2qc\operatorname{Res}(R,U)$, taking the absolute resultant to be one for $R=\pm1$. Let $E$ be the union of the allowed residue classes modulo $2q$ for integrality and evenness, with finitely many inadmissible values removed. Assume there are infinitely many completions. Sample uniformly from $t\in E$, $1\le |t|\le X$.
\begin{theorem}
The ratio $V(t)/|R(t)|$ has a limiting law assigning probability one to a countable subset of the positive rationals. Its mean logarithm converges to a finite constant $C$, so that
\[
 {\mathbb E}_X\log V(t)=(\deg R)\log X+\log|\operatorname{lc}(R)|-\deg R+C+o(1).
\]
For $r=\deg R\ge1$ with largest root multiplicity $m_*$ and any $0<\gamma<1/m_*$, uniformly for $Y\ge1$,
\[
 {\mathbb P}_X\{V(t)<|R(t)|/Y\}\ll_\gamma Y^{-\gamma}+X^{-1/2}.
\]
Constants may depend on the fixed polynomials. The assertions apply to all completion parameters together, without a uniformity claim for arbitrary subsequences.
\end{theorem}
\begin{proof}
At a prime outside $S$, a factor of $R(t)$ cannot divide $U(t)$, and all primes of $H(t)$ divide $U(t)$. At a prime in $S$ dividing $U(t)$ no power is retained. Consequently the exact formula is
\[
 \frac{V(t)}{|R(t)|}=\frac{|c|}{q}\prod_{p\in S,\ p\mid U(t)} p^{v_p(q)-v_p(c)-v_p(R(t))}.
\]
The constant case is periodic. Otherwise write $W(t)=\prod_{p\in S}p^{v_p(R(t))}$. Thus $c_1/W(t)\le V(t)/|R(t)|\le c_2$ for fixed positive $c_1,c_2$.

Write $Q$ for the primitive squarefree part of $R$. Thus $R$ divides $C_0Q^{m_*}$ for a fixed nonzero integer $C_0$, and $m_*\le2$ by the real-root argument above. Fix $p\in S$, and put $a=v_p(\operatorname{Res}(Q,Q'))$. Whenever $p^k\mid Q(t)$ with $k>a$, the resultant identity gives $v_p(Q'(t))\le a$. If two such solutions are equal modulo $p^{a+1}$, Taylor expansion implies
\[
 v_p(Q(t)-Q(u))=v_p(t-u)+v_p(Q'(u))\quad(t\ne u).
\]
Hence within each of these finitely many initial classes the solutions coincide modulo $p^{k-a}$. For $p^e\mid R(t)$ take $k=\lceil(e-v_p(C_0))/m_*\rceil$. The small cases $k\le a$ cost a fixed constant. Combining the classes at the finitely many primes by the Chinese remainder theorem gives, for every $S$-supported positive integer $m$,
\[
 {\mathbb P}_X(m\mid R(t))\ll m^{-1/m_*}+X^{-1}.
\]
Since $W(t)\ll X^r$, there are $O((1+\log X)^{|S|})$ possible values. Sum the bound over $m$ exceeding a fixed multiple of $Y$ and use $\sum_m m^{\gamma-1/m_*}<\infty$ on this support. This proves the tail estimate.

For fixed $m$, the event $W(t)=m$ together with any specified subset of $S$ dividing $U(t)$ is periodic, using modulus $\operatorname{lcm}(2q,\prod_{p\in S}p^{1+v_p(m)})$ before the finite exclusions. Its limiting frequency is the fraction among allowed classes. The same tail estimate for $W$ gives total mass one. Assign these masses to the ratios in the exact formula. Integrating the tail for $\log W$ above any fixed threshold $M$ up to $O(1+\log X)$ gives a bound $O(e^{-\gamma M}+X^{-1/2}\log(2X))$ for the expected excess. This justifies passage to the mean logarithm, and specifies $C$ by a convergent sum. Finally the mean of $\log|t|$ on the progressions is $\log X-1+o(1)$ by partial summation. Expanding $\log|R(t)|$ at infinity gives the formula.
\end{proof}

\section{Dependence between the two losses}
Take the polynomial completion of degree at least three and sample uniformly over all admissible parameters with $1\le |t|\le X$. Suppose all $K_i\ne0$. Here the retained fraction uses the full output neighbour as denominator. The preceding theorem used the residual factor $|R(t)|$ instead. Write $V_\pm$ for the two retained divisors and $L_\pm=\log(|P(t)\pm1|/V_\pm(t))$. For each odd $p\mid M$ put
\[
 Z_{p,\pm}=\mathbf1_{p\mid U(t)}v_p(P(t)\pm1),\qquad
 \mu_p=\sum_{e\ge1}\lim_{X\to\infty}\mathbb P_X(Z_{p,-}\ge e).
\]
\begin{theorem}
With the full admissible sample specified above, the pairs $(Z_{p,-},Z_{p,+})$ are independent across primes in the limiting distribution. The covariance satisfies
\[
 \lim_{X\to\infty}\operatorname{Cov}_X(L_-,L_+)=-\sum_{p\mid M,\ p>2}(\mu_p\log p)^2.
\]
It is negative precisely when a loss occurs at some admissible parameter. If $(M,2q)=1$ and all roots of $P-1$ modulo $p\mid M$ shared with $U$ are simple roots of $P-1$, let $r_p$ count these distinct shared residues. Then $\mu_p=r_p/(p-1)$ and
\[
 \lim_{X\to\infty}\mathbb E_X e^{-L_\pm}=\prod_{p\mid M}\left(1-\frac{r_p}{p+1}\right),\qquad
 \lim_{X\to\infty}\mathbb P_X(L_-=L_+=0)=\prod_{p\mid M}\left(1-\frac{2r_p}{p}\right).
\]
\end{theorem}
\begin{proof}
Only odd primes dividing $M$ contribute, by the bound on $G$. Thus $L_\pm=\sum_p Z_{p,\pm}\log p$ over these primes. Up to finite exceptions the admissibility conditions are $2\mid a_it$ for all $i$ and $2q\mid qP(t)$. They factor prime by prime. The event $Z_{p,\pm}\ge e$ tests $p\mid U(t)$ and $p^{e+v_p(q)}\mid q(P(t)\pm1)$. Hence the Chinese remainder theorem gives independence for any fixed truncation, even at primes dividing $q$. Negation of $t$ interchanges the two signs. Their product at one prime is zero because the outputs differ by two.

For clarity, the root count in the preceding proof applied to the primitive part of $q(P\pm1)$ gives $\mathbb P_X(Z_{p,\pm}\ge e)\ll_p p^{-e/2}+X^{-1}$, absorbing the content and denominator into the constant. The exponents are $O(\log(2X))$. Summing with weights $2e-1$ bounds the omitted second moments beyond level $h$ in the limit superior by $O_p((h+1)^2p^{-h/2})$, including the boundary term at $h$. Cauchy--Schwarz thus permits removal of truncations in the mixed moments. The diagonal covariances equal $-\mu_p^2$, and all others vanish. Any one loss persists on a positive-density residue class at exponent one.

Under the simplicity hypothesis each of the $r_p$ residues lifts uniquely through all powers of $p$ for $P-1$, and its negative does so for $P+1$. Thus the probability of either specified side having exact exponent $e\ge1$ is $r_p(p^{-e}-p^{-e-1})$. Summing gives the three formulas.
\end{proof}

\section{An explicit cubic}
For $(a_1,a_2,a_3,a_4)=(60,-120,-180,-360)$ direct expansion gives $D=-600t$ and $P=-150t(72t-1)(72t+1)$. The stripped constants are $7,1,17,7$. The two slopes contributing at seven coincide modulo seven. The excluded classes are $\pm2$ modulo seven and $\pm5$ modulo seventeen. Thus $G=1$ has density 75/119. At $t=5$ the four separate gcds are $7,1,17,7$, whereas $G=119$ because $z=-97199250$ supplies just one factor of seven. At $t=2$ and $t=9$ the individual gcds are identical, namely $7,1,1,7$, yet $G=49$ and $G=7$, respectively. Modulo 119 one can decide whether $G=1$, while 833 suffices for the multiplicities. These cases also distinguish support from multiplicity.

At $t=149$ we have $P(t)-1=-7^3\cdot7499303557$, $v_7(U(t))=2$ and $G=49$. The gcd records two factors of seven. To obtain $V_-$ one must remove all three, leaving $7499303557$.

The critical points satisfy $t^2=1/15552$ and $P(t)=100t$ there. Neither critical value is $\pm1$, so each side admits exponent $2/3-\epsilon$. Enumeration modulo $833=7^2\cdot17$ gives counts $525,180,70,30,24,4$ for $G=1,7,17,49,119,833$, respectively.

For this example the centre itself has a new prime relative to the input centres at every positive $t$. Both $72t\pm1$ exceed one and are coprime to $6t$. At most one is divisible by five, so the other is coprime to $360t$, the least common multiple of the input magnitudes.
\paragraph{Joint law of the two losses.}
Write $V_-,V_+$ for the parts of $|P-1|,|P+1|$ coprime to $U$, respectively. At $p=7,17$ let $E_{p,-}$ and $E_{p,+}$ be the exponents removed on each side. In the limit over positive integers $t$ the vectors for the two primes are independent. For each prime the probabilities are
\[
 \Pr((0,0))=1-2/p,\qquad
 \Pr((e,0))=\Pr((0,e))=(p-1)/p^{e+1}\quad(e\ge1).
\]
Indeed $P-1$ has a root at 2 modulo seven and at 5 modulo seventeen. The derivatives there are 6 and 10 respectively modulo the indicated primes. Each residue also kills $U$, and negating the residue exchanges the signs. The slope calculation excludes all other loss classes. Each root lifts uniquely at every prime power since the derivative is a unit. The frequency for exact exponent $e$ is therefore $p^{-e}-p^{-e-1}$. The Chinese remainder theorem gives the joint frequencies, whose total mass is one. In particular zero is a limit point of the retained fractions, with no atom there.

For either sign the mean retained fraction is
\[
 \lim_{X\to\infty}\frac1X\sum_{1\le t\le X}\frac{V_\pm(t)}{|P(t)\pm1|}
 =\prod_{p\in\{7,17\}}\left(1-\frac1p+\sum_{e\ge1}\frac{p-1}{p^{2e+1}}\right)=\frac{119}{144}.
\]
The fractions are bounded by one, so truncation of the probability law is legitimate. The probability of no loss on either side is 75/119. The expected exponent removed on either specified side at $p$ is $1/(p-1)$. Hence the logarithmic constant for either side is $C=-(\log 7)/6-(\log 17)/16$. The limiting covariance is $-(\log 7/6)^2-(\log 17/16)^2$. At each prime the two losses are mutually exclusive. This calculation removes whole prime powers from an output, whereas $G$ counts only their shared multiplicity.

\paragraph{Contributions and use of AI.} Hugejile Liang proposed the research problems, the principal claims and the overall research design, and directed the work. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) assisted in parts of the derivations, in literature and novelty searches, in writing and checking numerical code and examples, and in drafting and revising the text. The text is a mix of human-written and AI-generated material. All arguments, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\end{document}